\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\allowdisplaybreaks[1]
\date{}
\title[Rates for B\'aez-Duarte projections]{Unconditional convergence rates for\\ B\'aez-Duarte projections}
\hypersetup{pdftitle={Unconditional convergence rates for Báez-Duarte projections},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the seventeenth paper in the series \emph{Complex Geometry of Integers}.}
\subjclass[2020]{Primary 11M26. Secondary 30H10, 41A25, 42A16}
\keywords{B\'aez-Duarte criterion, orthogonal projections, Mellin transform, Riemann zeta function, approximation rate}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\TT}{\langle t\rangle}
\begin{document}
\begin{abstract}
We estimate the rate at which orthogonal projections of the
indicator of $[1,\infty)$ onto the first $N$ integer dilates of the
fractional part converge to their limiting projection in
$L^2((0,\infty),dx/x^2)$. The error in norm is
$O(1/\log\log N)$, both for the full spaces and under the zero-slope
constraint. The estimate is unconditional and uniform between any
two truncations $M\ge N$. For each fixed coefficient the error is
$O((\log\log N)^{-2})$. Direct coefficient tests also give
uniform convergence for indices up to $(\log\log N)^{2-\eps}$ for
each fixed $0<\eps<2$ and weighted estimates for growing blocks and
the full coefficient sequence. With $L=\log\log N$, the $\ell^2$ error
of the coefficients divided by their indices is $O(\log(2+L)/L)$.
We also prove uniform logarithmic moment
bounds in the original and Mellin variables. The proof propagates
a truncation estimate for finite Dirichlet polynomials through a
narrow domain of complex shifts. The limiting distances from the
indicator function remain undetermined.
\end{abstract}
\maketitle

\section{Two projection problems}
In $\HH=L^2((0,\infty),dx/x^2)$ set
\[
 \chi(x)=\ind_{[1,\infty)}(x),\qquad e_n(x)=\{x/n\},\qquad
 e_n^0=e_n-e_1/n .
\]
Braces denote the fractional part. Let $\B_N$ be the span of
$e_1,\ldots,e_N$ and $\B_N^0$ the span of $e_2^0,\ldots,e_N^0$.
Write $P_N,P_N^0$ for the corresponding orthogonal projections,
and $P,P^0$ for the projections onto the respective closed spans
$\B,\B^0$. Put
\[
 p_N=P_N\chi,\qquad p_N^0=P_N^0\chi,\qquad
 p=P\chi,\qquad p^0=P^0\chi .
\]
The second space imposes zero slope on $(0,1)$.

\begin{theorem}\label{main}
Uniformly for integers $M\ge N\ge3$,
\begin{equation}\label{rate}
 \norm{p_M-p_N}^2+\norm{p_M^0-p_N^0}^2
                    \ll (\log\log N)^{-2}.
\end{equation}
The bound holds also for $M=\infty$, with $p_\infty=p$ and
$p_\infty^0=p^0$.
\end{theorem}

Writing $d_N=\norm{\chi-p_N}$ and $d_\infty=\norm{\chi-p}$ gives
\[
 0\le d_N^2-d_\infty^2=\norm{p-p_N}^2\ll(\log\log N)^{-2}.
\]
The same formula holds with superscript zero. The limiting distances
remain undetermined. The B\'aez-Duarte criterion \cite{BD} states
that $d_\infty=0$ is equivalent to the Riemann hypothesis.
Under that hypothesis Balazard and de Roton \cite{BR} obtain
$d_N^2\le(\log\log N)^{5/2+o(1)}(\log N)^{-1/2}$.
The online manuscript \cite[Theorem 6]{BT} states sharper asymptotics
for both excesses assuming finitely many off-line zeros.
Our bound requires no restriction on their number.

Balazard \cite[\S\S5--6]{Bal} proved convergence of the individual
coefficients and asked for quantitative estimates for both projection
errors in the final unnumbered problem of Section 6. Write
\[
 p_N=\sum_{m\le N} c(m,N)e_m,\qquad
 p_N^0=\sum_{2\le m\le N} c^0(m,N)e_m^0 .
\]
Uniqueness follows from successive jumps at positive integers.
The following estimate allows $m$ to grow.

Extend finite coefficient lists by zero past the truncation point.
With $M=\infty$ use the coefficientwise limits. Write
$\Delta_m=c(m,M)-c(m,N)$ or $\Delta_m=c^0(m,M)-c^0(m,N)$, with
$\Delta_1=0$ in the latter case.

\begin{theorem}\label{coeff}
For $M\ge N\ge3$ and $m\ge1$,
\begin{equation}\label{pointwise}
 |\Delta_m|\ll
 \frac{m\sqrt{\log(2m)}}{(\log\log N)^2+\log(2m)}.
\end{equation}
For each positive integer $K$,
\begin{equation}\label{blockrate}
 \left(\sum_{m\le K}\frac{|\Delta_m|^2}{m^2}\right)^{1/2}
 \ll \frac{\sqrt{\log(2K)}\log\log(3K)}{(\log\log N)^2}.
\end{equation}
For the entire sequence, with $L_N=\log\log N$,
\begin{equation}\label{global}
 \left(\sum_{m\ge1}\frac{|\Delta_m|^2}{m^2}\right)^{1/2}
 \ll \frac{\log(2+L_N)}{L_N}.
\end{equation}
\end{theorem}

In particular $\max_{m\le(\log\log N)^{2-\eps}}|\Delta_m|=o(1)$
for any fixed $0<\eps<2$, uniformly in $M$. The factor $1/m^2$ in \eqref{global} weights the errors
at all indices, including those beyond the truncation.

For $s_t=1/2+\ii t$ use the Mellin transform
$\widehat f(t)=\int_0^\infty f(x)x^{-s_t-1}\,\dd x$ in the
Plancherel sense, and set $\TT=(1+t^2)^{1/2}$.

\begin{theorem}\label{moments}
For $f=p_M$ or $p_M^0$, uniformly in $1\le M\le\infty$,
\begin{equation}\label{mom}
 \int_1^\infty(\log x)|f(x)|^2\,\frac{\dd x}{x^2}
 +\int_\R\log\TT\,|\widehat f(t)|^2\,\frac{\dd t}{2\pi}\ll1.
\end{equation}
The estimate holds also for $\chi-f$.
\end{theorem}
In particular the squared norm beyond $X\ge2$ is $O(1/\log X)$.
This concerns a projection taken on the full half-line.

\subsection{Relation to spectral synthesis}
Theorem 1.1 of Howe, Huffman, Kohlmeyer and Kruer \cite{HHKK}
characterizes $\B^0$ within the step space by vanishing of the
Mellin transform at the zeros of $\zeta$ to the right of the
critical line, with multiplicity. Their variable on $(0,1)$ is
$1/x$ here. This also gives the converse in Question 2 of \cite{Bal}.
Indeed, subtracting the slope times $e_1$ leaves a step function
that vanishes on $(0,1)$. The jump Dirichlet series of $e_1$ is
$-\zeta(s)$, and for the remaining step function the series is
$s$ times its Mellin transform. Thus holomorphy of the quotient
in that question gives precisely the required vanishing.

We use the step regularity and reflection ideas of \cite{HHKK}.
The quantitative issue is how well a shifted finite polynomial
can be approximated using the first $N$ basis vectors. We prove
an almost isometric upper bound for real shifts $u$ and a uniform
bound for imaginary shifts of size $O(u^{3/2})$. Three circles then
propagate a small truncation error down to
$u\asymp(\log\log N)^{-2}$. We work at finite $M$ throughout the
estimates and pass to the closed spans by nested projections.

\section{Step functions and imaginary frequencies}
The inner product is linear in its first variable. Define
\[
 \psi(x)=x\ind_{(0,1)}(x),\qquad
 \lambda(f)=\ang{f,\psi},\qquad Qf=f-\lambda(f)e_1 .
\]
Thus $\norm{\psi}=1$, $\lambda(e_n)=1/n$, and $Q\B_M=\B_M^0$.
For $h\in\B_M^0$ write
\begin{equation}\label{ha}
 h(x)=-\sum_{n\le M}a_ne_n(x)=\sum_{n\le M}a_n\lfloor x/n\rfloor,
 \quad W(s)=\sum_{n\le M}a_n n^{-s},\quad W(1)=0 .
\end{equation}
In particular $h$ is bounded and constant on each unit cell.
Its Mellin transform is
\begin{equation}\label{g}
 g(s)=\int_1^\infty h(x)x^{-s-1}\,\dd x
     =\frac{\zeta(s)}s W(s)\qquad(\re s>0).
\end{equation}
Integrate the floors for $\re s>1$ and continue across $1$.
For $0<\re s<1$ the transform of $e_n$ is
$-\zeta(s)n^{-s}/s$, by the same integral after subtraction of
the linear term and scaling. The transform $g$ belongs to
$H^2(\re s>1/2)$ with norm $\norm h$ by Plancherel in $y=\log x$.
All constants below are independent of $M$.

\begin{lemma}\label{step}
For $a>0$, $0<r<1/2$, $r\le a$,
\[
 \norm{\TT^r g(s_t+a)}_{L^2(\dd t/(2\pi))}
   \ll_{a,r}\norm h.
\]
The constants are uniform on compact subsets of these parameters.
\end{lemma}
\begin{proof}
We give the step estimate used in \cite[Lemma 2.1]{HHKK}.
The function transformed is $\e^{-(1/2+a)y}h(\e^y)$ on $y\ge0$,
extended by zero. Its piece on
$[\log j,\log(j+1))$ has length $\delta_j\asymp1/j$ and
size at most $H_j=|h(j)|j^{-1/2-a}$. The squared fractional
Sobolev norm of this piece extended by zero is
$O_{a,r}(H_j^2\delta_j^{1-2r})$.
Indeed, the difference integral with kernel $|y-z|^{-1-2r}$
uses the derivative bound $(1/2+a)H_j$ inside the interval,
and the integral of the distance to each endpoint to the power
$-2r$ for crossing pairs. This integral together with the
squared $L^2$ norm is equivalent to the squared Fourier norm with
weight $\TT^{2r}$, by Plancherel applied to translations and
scaling the increment. For each pair $y,z$ at most two pieces
contribute to the difference. Summing gives the bound since
$\sum_{j\ge1}|h(j)|^2j^{-2-2a+2r}\ll\norm h^2$.
\end{proof}

We record the interpolation step with its constant at the left
boundary. Suppose $H$ lies in this Hardy space, with norm at most
$\norm h$, and $\norm{\TT^\beta H(s_t+a)}_2\le C\norm h$ for
$\beta>0$. Then
\begin{equation}\label{interp}
 \norm{\TT^{\beta u/a} H(s_t+u)}_2\le \e^{C' u}\norm h
                            \qquad(0<u\le a).
\end{equation}
Here and below the frequency measure is $\dd t/(2\pi)$.
Pair $\e^{w^2}\TT^{\beta w/a}H(s_t+w)$ with a compactly supported
unit vector in $L^2$. The pairing is bounded in the strip for each
test by the Hardy bound and compact support. It is continuous to
the boundary by the $L^2$ trace and continuity of translations.
On $\re w=0$ the bound is $\norm h$, and on $\re w=a$
the cost of translating the weight is polynomial in $|\im w|$,
absorbed by the Gaussian. The three-lines theorem and duality give
\eqref{interp} with a constant depending only on $C,\beta,a$.

\section{Quantitative estimates for complex shifts}

Define the entire $\B_M$-valued map
\begin{equation}\label{defU}
 U_w h=-\sum_{n\le M}a_n n^{-w}e_n,\qquad
 \widehat{U_wh}(t)=\frac{\zeta(s_t)}{s_t} W(s_t+w).
\end{equation}
Our first objective is to bound this map uniformly in its length.
Put
\[
 a=11/20,\qquad r=49/100,\qquad
 \kappa=(r-1/5)/a=29/55>1/2 .
\]
Write $z=s-1/2$. For each pair of conjugate zeta zeros
$1/2+c\pm\ii\gamma$, $c>0$, $\gamma>0$, include the factor
\[
 \frac{(z-c)^2+\gamma^2}{(z+c)^2+\gamma^2}
\]
in a product $b(s)$, with multiplicities. We use the classical
Hadamard product for the completed zeta function, the functional
equation and the Riemann--von Mangoldt estimate in \cite{Tit}.
In particular there are $O(\log(2+|T|))$ ordinates in each unit
interval about $T$. Thus the product converges locally normally
away from its poles since the paired errors are $O_K(\gamma^{-2})$
on compact sets $K$ for large $\gamma$. It is bounded by one in
the right half-plane $\re s>1/2$ and unimodular on the boundary.

Set
\[
 G(s)=g(s)/b(s),\qquad
 A(s)=\frac{s-1}{s}\frac{\zeta(s)}{b(s)},\qquad
 F(s)=\xi(s)/b(s),
\]
where $\xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$.
All apparent singularities in that half-plane are removable by
\eqref{g}. There $A$ is zero-free and $G$ has Hardy norm at most
$\norm h$. To see the norm assertion divide by finite partial
Blaschke products first. The quotients are in $H^2$ since the
reciprocal is bounded away from fixed neighborhoods of its finitely
many poles and the poles cancel. The boundary norm is unchanged.
Fatou's lemma on each inner vertical line gives the assertion.

By the critical-line bound $|\zeta(s_t)|\ll\TT^{1/5}$, for which
\cite{PY} more than suffices, one has
\[
 |A(s)|\ll |1+s|^{1/5}\qquad(\re s\ge1/2).
\]
Indeed $(s-1)\zeta(s)/(s(1+s)^{1/5})$ is bounded by
Phragm\'en--Lindel\"of in $1/2\le\re s\le2$ and the Euler product
farther right. Dividing by finite partial products leaves the
boundary bound unchanged, by the maximum principle for bounded
analytic functions of a half-plane. Pass to the limit.
At $s=s_t+a$ the Euler product bounds $1/\zeta(s)$, whence
$|1/b(s_t+a)|\ll\TT^{1/5}$. Lemma~\ref{step} and \eqref{interp}
give
\begin{equation}\label{gain}
 \norm{\TT^{\kappa u}G(s_t+u)}_2\le\e^{Cu}\norm h
                          \qquad(0<u\le a).
\end{equation}

\begin{lemma}\label{ratio}
For $w=u+\ii v$, $0<u\le a$ and $|v|\le1/4$,
\begin{equation}\label{ratioeq}
 \left|\frac{\zeta(s_t)}{A(s_t+w)}\right|
 \le \exp\big(C(u+|v|+v^2/u^2)\big)
       \TT^{u/2+C(|v|+v^2/u^2)} .
\end{equation}
\end{lemma}
\begin{proof}
The Hadamard product for $\xi(1/2+z)$ pairs opposite roots.
Evenness removes the linear exponential. Upon division by $b$,
a quartet off the line gives the factor
$(((z+c)^2+\gamma^2)/(c^2+\gamma^2))^2$.
A pair on the line gives $1+z^2/\gamma^2$.
Thus all roots of the resulting product in $z$ are of the form
$-c+\ii\gamma$ with $c\ge0$, now using signed ordinates. Each
individual distance increases or stays constant along horizontal
motion to the right from the imaginary axis.

Separate out as linear factors the roots with $|t-\gamma|\le1$.
For each such root the squared distance ratio is bounded by
\[
 \frac{c^2+(t-\gamma)^2}{(c+u)^2+(t+v-\gamma)^2}
 \le 1+v^2/u^2 ,
\]
by Cauchy--Schwarz applied to $(t+v-\gamma)-v$ and
$(c+u)^2\ge c^2+u^2$. The total number is $O(\log(2+|t|))$.

After these factors are removed the logarithmic derivative is
$O(\log(2+|t|))$ on $s_t+u+\ii\tau$, $|\tau|\le1/4$.
Indeed, at $2+\ii t$ this follows from the Euler product and
Stirling's formula for $\xi'/\xi$. The correction $b'/b$ is
$O(\sum_\gamma(1+(t-\gamma)^2)^{-1})=O(\log(2+|t|))$ there,
and removing the local roots has the same cost.
In moving to the specified point the changes of the remaining
reciprocal distances in the logarithmic derivative are bounded
in modulus by $C/(t-\gamma)^2$ per root. Their sum is absolutely
convergent with the same bound, by grouping ordinates in unit
intervals. Horizontal motion for the remaining product is still
monotone in modulus, so only the vertical segment costs a factor
$\exp(C|v|\log(2+|t|))$ in the ratio.

Finally $F(s)=D(s)A(s)$ with $D(s)=s^2\pi^{-s/2}\Gamma(s/2)/2$,
and $|A(s_t)|=|\zeta(s_t)|$. Along the segments above,
$\re(D'/D)=\frac12\log\TT+O(1)$ and $\im(D'/D)=O(1)$
by Stirling's formula and compactness at bounded heights.
Multiplying the estimate for $|F(s_t)/F(s_t+w)|$ by
$|D(s_t+w)/D(s_t)|$ proves \eqref{ratioeq}.
\end{proof}

\begin{proposition}\label{transport}
There are absolute positive constants $c_0,c,C$ such that
for $0<u\le a$,
\begin{align}
 \norm{U_u h}&\le\e^{Cu}\norm h,\qquad
 \norm{U_{u+\ii v}h}\ll \norm h\quad(|v|\le c_0 u^{3/2}),\label{normu}\\
 \dist(U_u h,\B_N)&\ll\norm h
       \exp\{-c(\log N)\exp(-C/\sqrt u)\} .\label{trunc}
\end{align}
\end{proposition}
\begin{proof}
By \eqref{g} we have $(s-1)G(s)=A(s)W(s)$ throughout
$\re s>1/2$, including the removable points. Since $A$ has no zeros
there, substitution in \eqref{defU} gives
\[
 \widehat{U_w h}(t)=
 \frac{s_t+w-1}{s_t}\frac{\zeta(s_t)}{A(s_t+w)}G(s_t+w).
\]
For $w=u$ the first factor has modulus at most one. By
\eqref{gain} and Lemma~\ref{ratio} this yields the first bound.
For complex shifts choose $c_0$ small enough that
$C(|v|+v^2/u^2)\le(\kappa-1/2)u$. Translate $t$ by $v$ in
\eqref{gain}, using comparability of the two frequency weights,
to get the second bound. On every compact subset of $\re w>1/2$
we likewise have $\norm{U_wh}\ll_K\norm h$, by \eqref{defU},
$W(s)=sg(s)/\zeta(s)$, the Euler product, the critical-line
bound and Lemma~\ref{step} with $r=1/5$.

Extend $a_n$ by zero beyond $M$. Integer jumps give
$\Delta h(j)=h(j)-h(j-1)=\sum_{n\mid j}a_n$, with $h(0)=0$.
By M\"obius inversion and Cauchy--Schwarz,
\begin{equation}\label{l1}
 \sum_n|a_n|n^{-7/4}
 \le \zeta(7/4)\sum_j|\Delta h(j)|j^{-7/4}\ll\norm h,
\end{equation}
since $\sum_j|\Delta h(j)|^2/j^2\ll\norm h^2$.
For $|w-2|\le1/4$ it follows that
\[
 \norm{(I-P_N)U_w h}\le
 \norm{e_1}\sum_{n>N}|a_n|n^{-\re w-1/2}
 \ll N^{-1/2}\norm h .
\]

Let $\delta(x)=c_1\min(1,x^{3/2})$ with $c_1$ sufficiently small.
For $0<x\le2$ the disks of radius $4\delta(x)$ about $x$ lie
in the union of the preceding narrow region and a fixed compact
subset of $\re w>1/2$, since $a>1/2$. They carry a common
bound $C_1\norm h$ for the norm of $(I-P_N)U_wh$.
Start at $x=2$ and replace $x$ by $\max(u,x-\delta(x)/2)$
until reaching $u$. There are at most $C_2(1+u^{-1/2})$ steps
by integrating $1/\delta(x)$. The next disk of radius
$\delta(x_{\rm next})$ lies inside the current disk of radius
$2\delta(x)$. Apply Hadamard's three-circles theorem at radii
$\delta(x),2\delta(x),4\delta(x)$ to each scalar pairing with
a unit vector. Relative to the common bound, the new bound is at most the square root of the preceding
relative bound. Taking the
supremum over the unit vectors proves \eqref{trunc}.
\end{proof}

\section{Projection differences and coefficient estimates}
For $j\ge1$ let $I_j=[j,j+1)$, $\omega_j=1/(j(j+1))$, and put
\[
 m_j=\omega_j^{-1}\int_{I_j}e_1(x)\frac{\dd x}{x^2},
 \qquad v_j=\omega_j^{-1}\ind_{I_j}-m_j\psi .
\]
For $f\in\B_M$ the step component $Qf$ has value
$\ang{f,v_j}$ on $I_j$. We have $\norm{v_j}\asymp j$ and
$m_j=1/2+O(1/j)$ by comparing $x^{-2}$ with $j^{-2}$ on the cell.

\begin{lemma}\label{tests}
For $h\in\B_M^0$ and $0<u\le a$,
\[
 |\ang{U_u h-h,y}|\ll u L_y\norm h,
 \qquad
 L_\chi=L_\psi=L_{e_1}=1,\qquad L_{v_j}=j^{3/2}\log(2j).
\]
\end{lemma}
\begin{proof}
Put $b_u=QU_u h$. Directly from \eqref{defU},
\[
 \lambda(U_u h)=-W(1+u),\quad
 b_u(j)=\sum_{n\le j}a_n n^{-u}\lfloor j/n\rfloor-jW(1+u).
\]
The Mellin transform of $b_u$ is
$\zeta(s)(W(s+u)-W(1+u))/s$, by \eqref{g}. Evaluation at $s=1$
gives $\ang{b_u,\chi}=W'(1+u)$. On a fixed neighborhood of
$[1,1+a]$, $W=sg/\zeta$ and its first two derivatives are
$O(\norm h)$ by the Hardy point bound, removability at $1$ and
Cauchy's estimates. As $W(1)=0$ the tests $\psi,\chi$ follow.

Writing $H_j=\sum_{l\le j}1/l$, we have
\[
 \sum_{n\le j}\frac{|a_n|}{n}
 \le\sum_{d\le j}\frac{|\Delta h(d)|}{d} H_{\lfloor j/d\rfloor}
 \ll\sqrt j\,\norm h ,
\]
since $\sum_{d\le j}(1+\log(j/d))^2\ll j$. Hence
\[
 |b_u(j)-h(j)|\ll u j^{3/2}\log(2j)\norm h
\]
by $1-n^{-u}\le u\log n$. This proves the $v_j$ estimate.
To pair $b_u-h$ with $e_1$, split $m_j$ into $1/2$ and its
remainder. The constant uses the $\chi$ estimate. The remaining
sum is $O(u\norm h\sum_{j\ge1}j^{-3/2}\log(2j))$.
Restoring $\lambda(U_u h)e_1$ proves the last assertion.
\end{proof}

\begin{proposition}\label{vectors}
Let $R_k$ denote either $P_k$ for all $k$ or $P_k^0$ for all $k$.
Suppose $y\in\HH$ satisfies, uniformly in $M$ and $h\in\B_M^0$,
\begin{equation}\label{testcond}
 |\ang{U_u h-h,y}|\ll u L_y\norm h\qquad(0<u\le a)
\end{equation}
with $L_y\ge0$ and an absolute implied constant. For $M\ge N\ge3$,
\begin{equation}\label{vectorbound}
 \norm{(R_M-R_N)y}\ll
  \frac{(\norm y^2+L_y\norm y)^{1/2}}{\log\log N}.
\end{equation}
\end{proposition}
\begin{proof}
First write $P_M y=\alpha e_1+h$ with $h\in\B_M^0$, so
$|\alpha|+\norm h\ll\norm y$.
Since $h-U_u h\in\B_M$, orthogonality gives
\[
 \norm{h-U_u h}^2
 =\norm{U_u h}^2-\norm h^2+
 2\re\ang{h-U_u h,y-\alpha e_1}
 \ll u(\norm y^2+L_y\norm y)
\]
by \eqref{normu}, \eqref{testcond} and the $e_1$ test of Lemma~\ref{tests}. Now
$\norm{(P_M-P_N)y}=\dist(P_M y,\B_N)$, so it remains to use
\eqref{trunc} for $U_u h$.

For $h=P_M^0y$ compare $h$ with $QU_u h$. In this case
$\norm{QU_u h}\le\norm{U_u h}+O(u)\norm h$ by the $\psi$ test.
The pairing with $y$ changes by at most $O(u)\norm h\norm y$.
Thus the same estimate follows by orthogonality in $\B_M^0$.
Since $Q$ is bounded and $Q\B_N=\B_N^0$, the cost of approximation
of $QU_u h$ in $\B_N^0$ is at most $\norm Q$ times the bound
in \eqref{trunc}.

Take $u=(D/\log\log N)^2$ with a fixed $D>2C$ for the $C$ in
\eqref{trunc}. For sufficiently large $N$ this lies in $(0,a]$
and \eqref{trunc} costs $O(\norm h\exp(-c\sqrt{\log N}))$.
The other $N$ are covered by contractivity. This gives
\eqref{vectorbound}.
\end{proof}

\subsection{Testing the coefficients directly}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $y=\chi$ in Proposition~\ref{vectors}. Increasing orthogonal
projections converge strongly to the projection onto the closed span,
which gives the estimate also at infinity.
\end{proof}

For either projection family set $D=R_M-R_N$. Since $D$ is an
orthogonal projection, Proposition~\ref{vectors} and Theorem~\ref{main}
give, for every test satisfying \eqref{testcond},
\begin{equation}\label{dualrate}
 |\ang{D\chi,y}|=|\ang{D\chi,Dy}|
 \ll\frac{(\norm y^2+L_y\norm y)^{1/2}}{(\log\log N)^2}.
\end{equation}
We first work with finite $M$. For $f=\sum_{n\le M}b_ne_n$ set
$q_j=\ang{f,v_j}$ and $q_0=0$. At $d\ge1$ the downward jump is both
$\sum_{n\mid d}b_n$ and $\lambda(f)-(q_d-q_{d-1})$. Therefore
\begin{equation}\label{cof}
 b_m=\ind_{\{m=1\}}\lambda(f)
       -\sum_{d\mid m}\mu(m/d)(q_d-q_{d-1})=\ang{f,y_m},
\end{equation}
where $b_m=0$ for $m>M$ and, with $v_0=0$,
\[
 y_m=\ind_{\{m=1\}}\psi-\sum_{d\mid m}\mu(m/d)(v_d-v_{d-1}).
\]
For the constrained basis the coordinates with $m\ge2$ are unchanged.
For $h\in\B_M^0$ the identity \eqref{defU} now gives exactly
\begin{equation}\label{directshift}
 \ang{U_u h-h,y_m}=(m^{-u}-1)\ang{h,y_m}.
\end{equation}
Hence \eqref{testcond} holds with $L_{y_m}=\log(2m)\norm{y_m}$.
The cell indicators in $y_m$ have disjoint supports after collecting
equal indices, each occurring at most twice. Their total squared
norm is $O(\sum_{d\mid m}d^2)=O(m^2)$. The coefficient of $\psi$
is bounded by a constant times the number of divisors of $m$.
Thus $\norm{y_m}\ll m$. By \eqref{dualrate} we obtain
\begin{equation}\label{individual}
 |\ang{D\chi,y_m}|\ll \frac{m\sqrt{\log(2m)}}{(\log\log N)^2}.
\end{equation}
Continuity gives the coefficientwise limits as $M\to\infty$.

\subsection{An estimate for a block of coefficients}

\begin{lemma}\label{blockop}
For $K\ge1$ and $f\in\HH$,
\[
 \left(\sum_{m\le K}\frac{|\ang{f,y_m}|^2}{m^2}\right)^{1/2}
 \ll \log\log(3K)\norm f .
\]
\end{lemma}
\begin{proof}
Define $q_j$ as above, set $z_d=(q_d-q_{d-1})/d$ and restrict
sequences to $1,\ldots,K$. Cell averaging and Cauchy--Schwarz give
\[
 \sum_{d\le K}|z_d|^2\ll\sum_{j\le K}\omega_j|q_j|^2
 \le \norm{Qf}^2\ll\norm f^2.
\]
By the definition of $y_m$, up to the term at $m=1$ it suffices
to bound the operator $Tz(m)=\sum_{d\mid m}\mu(d)z_{m/d}/d$ on
this Euclidean space. Write $S_pz(m)=z_{m/p}$ if $p\mid m$, and
zero otherwise. These are commuting contractions, and
$T=\prod_{p\le K}(I-S_p/p)$ over primes.

Set $Y=\max(3,\log(3K))$. The factors at $p\le Y$ cost at most
$\prod_{p\le Y}(1+1/p)\ll\log Y$. Indeed for $\eta=1/\log Y$,
$\sum_{p\le Y}(p^{-1}-p^{-1-\eta})\le
\eta\sum_{p\le Y}(\log p)/p\ll1$, since
$\sum_{p\le Y}\lfloor Y/p\rfloor\log p\le\log(\lfloor Y\rfloor!)$.
Comparison with $\zeta(1+\eta)$ gives the bound.
For $B=\sum_{Y<p\le K}S_p/p$, at most $\log K/\log Y$ summands
contribute at any index. Thus
\[
 \norm{Bz}_2^2\le\frac{\log K}{\log Y}
 \sum_{Y<p\le K}\frac{\norm{S_pz}_2^2}{p^2}\ll\norm z_2^2.
\]
Entrywise, the absolute value of the product of the remaining
factors applied to $z$ is bounded by $\exp(B)|z|$. Each product of
$j$ distinct shifts occurs $j!$ times in $B^j$ with its weight.
Thus the remaining cost is at most $\exp(\norm B)\ll1$.
\end{proof}

For a unit vector $(a_m)_{m\le K}$ put $y=\sum_{m\le K}a_m y_m/m$.
By Lemma~\ref{blockop}, $\norm y\ll\log\log(3K)$.
By \eqref{directshift} and the same lemma, \eqref{testcond} holds
with $L_y=\log(2K)\log\log(3K)$. Substitution in \eqref{dualrate}
and duality, taking $a_1=0$ in the constrained case, give \eqref{blockrate} for finite $M$, and continuity
gives it for $M=\infty$.

\section{Logarithmic moments of the projections}

Define $L e_n=(\log n)e_n$ on finite combinations, so that
$Lh=-\partial_u U_u h|_{u=0}$. Denote the two terms in
\eqref{mom} by $X_f,T_f$, respectively.
\begin{lemma}\label{dissip}
For $h\in\B_M^0$,
\[
 T_h\le X_h+C\norm h^2,\qquad
 \re\ang{Lh,h}=X_h-\tfrac12 T_h+O(\norm h^2).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{step} and \eqref{interp} to $g$ itself,
with $a=r=\beta=1/4$ there. Subtracting the unweighted
Plancherel identity gives
\[
 \int_\R(\TT^{2u}-1)|g(s_t+u)|^2\,\frac{\dd t}{2\pi}
 \le (\e^{Cu}-1)\norm h^2
 +\int_1^\infty(1-x^{-2u})|h(x)|^2\,\frac{\dd x}{x^2}.
\]
Divide by $2u$ and use Fatou's lemma as $u\downarrow0$.
The last integral divided by $2u$ is at most $X_h$,
finite since $h$ is bounded.

At points off the zeros, differentiation gives
\[
 \widehat{Lh}(t)=-g'(s_t)+
  \left(\frac{\zeta'}{\zeta}(s_t)-\frac1{s_t}\right)g(s_t).
\]
The first term is the transform of $(\log x)h(x)$.
The coefficient of $g$ has real part
$-\frac12\log\TT+O(1)$, since $\xi$ is real on the line and
$\re(\xi'/\xi)=0$ there wherever defined. This follows on expanding
the gamma factor by Stirling's formula. The exceptional points
have measure zero and $g$ vanishes there. Pairing by Plancherel
proves the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{moments}]
Dividing the first three estimates in Lemma~\ref{tests} by $u$
and passing to zero gives
\[
 |\lambda(Lh)|+|\ang{Lh,\chi}|+|\ang{Lh,e_1}|\ll\norm h .
\]
Write $p_M=\alpha e_1+h$. Then $Lh\in\B_M$ and
$\ang{Lh,h}=\ang{Lh,\chi-\alpha e_1}=O(1)$.
For $h=p_M^0$ use $QLh\in\B_M^0$ to obtain
$\ang{Lh,h}=\ang{QLh,\chi}+\lambda(Lh)\ang{e_1,h}=O(1)$.
Lemma~\ref{dissip} gives $X_h+T_h\ll1$ in both cases.
The same moments of $e_1$ and $\chi$ are finite, by boundedness
on $[1,\infty)$ and their transforms $-\zeta(s_t)/s_t$ and
$1/s_t$ using \cite{PY}. This proves the assertions for finite
$M$. Truncating the weights, passing to the norm limit and then
increasing the truncation proves them for $M=\infty$.
\end{proof}

\begin{proof}[Proof of \eqref{pointwise}]
It remains to complement \eqref{individual} for large $m$.
Let $w(x)=1+\max(0,\log x)$. By Theorem~\ref{moments},
$\norm{w^{1/2}D\chi}\ll1$. The cell representation of $y_m$ gives
\[
 \norm{w^{-1/2}y_m}^2\ll
 m+\sum_{d\mid m}\frac{d^2}{\log(2d)}
 \ll \frac{m^2}{\log(2m)}.
\]
Indeed $m$ covers the squared coefficient of $\psi$ by pairing
divisors. The cells with $d\le\sqrt m$ contribute $O(m^{3/2})$
by summing over all integers in this range, and for the remaining
divisors use $\sum_{d\mid m}d^2\le m^2\zeta(2)$.
Weighted Cauchy--Schwarz now gives $|\Delta_m|\ll m/\sqrt{\log(2m)}$.
Combining this with \eqref{individual} proves \eqref{pointwise}.
\end{proof}

\subsection{The full sequence of coefficients}

\begin{proof}[Proof of \eqref{global}]
Write $f=D\chi$ and let $z_d=(q_d-q_{d-1})/d$ as in
Lemma~\ref{blockop}, now for all $d\ge1$. Theorem~\ref{moments}
bounds $\norm{w^{1/2}f}$ uniformly, where $w(x)=1+\max(0,\log x)$.
It also bounds $\norm{w^{1/2}Qf}$ since $e_1$ has finite logarithmic
moment and $\lambda$ is bounded. Weighted cell averaging thus gives
\begin{equation}\label{inputmoment}
 \sum_{d\ge1}\log(2d)|z_d|^2
 \ll \sum_{j\ge1}\omega_j\log(2j)|q_j|^2
 \ll \norm{w^{1/2}Qf}^2\ll1 .
\end{equation}
Here $q_j$ is the weighted cell average of $Qf$ even at $M=\infty$.

On $X<m\le X^2$ for an integer $X\ge2$, the sequence $\Delta_m/m$
equals $-(Tz)(m)$ by \eqref{cof}, using $T$ from Lemma~\ref{blockop}
truncated at $X^2$. The contribution from $d>X^{1/4}$ in the input
$z_d$ has Euclidean norm
$\ll\log\log(3X)/\sqrt{\log X}$ by the operator bound there and
\eqref{inputmoment}. For $d\le X^{1/4}$, the output from $z_d$ is
supported on multiples $m=jd$. By the triangle inequality its
combined contribution is bounded by
\[
 \sum_{d\le X^{1/4}} |z_d|
 \left(\sum_{j>X/d} j^{-2}\right)^{1/2}
 \ll X^{-1/2}\norm z_2\left(\sum_{d\le X^{1/4}}d\right)^{1/2}
 \ll X^{-1/4}.
\]
Use the disjoint ranges with $X=K^{2^i}$ for $i\ge0$, $K\ge2$.
Since $\log X=2^i\log K$, summing their squared bounds gives
\[
 \left(\sum_{m>K}\frac{|\Delta_m|^2}{m^2}\right)^{1/2}
 \ll\frac{\log\log(3K)}{\sqrt{\log K}} .
\]
Taking $K=\lceil\exp(L_N^2)\rceil$ and applying \eqref{blockrate}
to the first $K$ terms proves \eqref{global}, also for bounded $L_N$.
\end{proof}

\paragraph{Finite checks.}
The script \texttt{anc/check.py} checks jump inversion, shifted
values, a finite-interval projection model and local distance ratios.
The script \texttt{anc/check\_coeff.py} checks the direct coefficient
tests, the finite shift product of Lemma~\ref{blockop} and the
tail decomposition in Section~5.1.
Both outputs are in \texttt{anc/}. These calculations test finite
identities. The rate estimates concern the full half-line.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on quantitative convergence of fractional-part projections as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, finite checks and preparation of the English manuscript. This included deriving the direct coefficient estimates and the weighted bounds for growing blocks and the full sequence. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}